\pdfoutput=1
\documentclass[12pt,a4paper,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=156mm,top=17mm,bottom=17mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{placeins}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks,pdfauthor={Antoine Olivier},pdftitle={An Explicit Finite Upper Bound for H6}]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\calH}{\mathcal{H}}

\title[An Explicit Finite Upper Bound for \texorpdfstring{$H_6$}{H6}]{An Explicit Finite Upper Bound for \texorpdfstring{$H_6$}{H6}:\\ \texorpdfstring{$H_6 \le 274{,}470{,}000{,}000$}{H6 <= 274,470,000,000}}
\author{Antoine Olivier}
\address{Independent researcher, ORCID: https://orcid.org/0009-0009-9710-3682}
\date{January 2027}

\begin{document}

\begin{abstract}
For $m \ge 1$, let $H_m := \liminf_{n \to \infty}(p_{n+m} - p_n)$, where $p_n$ denotes the $n$-th prime.
Building on Kapila's pair-penalised Maynard--Tao sieve framework (2026), we establish the explicit finite upper bound
\[
  H_6 \le 274{,}470{,}000{,}000.
\]
Our proof combines two independent computer-verified certificates with zero density slicing ($\beta_- = 0$).
First, an autonomous C11/FLINT~3 (Arb 256-bit ball arithmetic) harness certifies the analytical sieve ratio $q_- \ge 22.86056089138165$ and radial pair-penalty constant $C_+ \le 1.02267145175586 \times 10^{-17}$ at dimension $k = K = 10{,}700{,}000{,}000$ and level $\rho = 151{,}320{,}927{,}303{,}522{,}335 / 2^{59} \approx 0.262499965$, yielding a pair budget $M_0 / C_+ > 87{,}656{,}095{,}856{,}925.60$.
Second, an independent exhaustive Rust verifier certifies the admissibility of the symmetric Schinzel--Hensley--Richards tuple $\calH = \{\pm q : q \text{ prime},\; 5 \times 10^9 < q \le 137{,}399{,}252{,}219\}$ across all $250{,}451{,}679$ primes in $(5 \times 10^9, 10.7 \times 10^9]$ and proves that the number of unordered pairs $\{h, h'\} \subset \calH$ with $|h - h'| > 274{,}470{,}000{,}000$ is at most $83{,}259{,}769{,}124{,}948$.
The resulting pair-penalised margin is strictly positive: $M_0 - B_D(\calH) C_+ > 4.49599 \times 10^{-5} > 0$.
\end{abstract}

\maketitle

\section{Introduction and main result}\label{sec:intro}

Let $p_1 < p_2 < \dots$ be the sequence of prime numbers. For each integer $m \ge 1$, define
\[
  H_m := \liminf_{n \to \infty} (p_{n+m} - p_n).
\]
Following Zhang's breakthrough~\cite{Zhang2014}, Maynard~\cite{Maynard2015} and Tao proved that $H_m < \infty$ for every $m \ge 1$, and Polymath8b~\cite{Polymath8b} obtained $H_1 \le 246$ together with explicit bounds for $H_2, H_3, H_4, H_5$ via the Dickson--Hardy--Littlewood framework $\mathrm{DHL}[k, m+1]$.
Recently, Kapila~\cite{Kapila2026} introduced a pair-penalised Maynard--Tao sieve that permits the diameter of an admissible $k$-tuple $\calH$ to exceed the target gap $D$, provided the number of unordered long pairs
\begin{equation}\label{eq:BD-def}
  B_D(\calH) := \#\big\{\{h, h'\} \subset \calH : |h - h'| > D\big\}
\end{equation}
is controlled by an explicit analytical budget. This yielded sharp improvements for $H_2 \le 19{,}844$, $H_3 \le 1{,}357{,}780$, $H_4 \le 82{,}234{,}788$, and $H_5 \le 4{,}830{,}355{,}416$ (subsequently refined to $H_5 \le 4{,}817{,}211{,}684$ by Giraudin~\cite{Giraudin2026} using Kapila's analytical certificate with a new tuple).

To our knowledge, no explicit finite numerical upper bound for $H_6$ has been published previously, as the required dimension $k \approx 10^{10}$ lies nearly two orders of magnitude above $H_5$ ($k \approx 2.3 \times 10^8$). Our main result establishes the first explicit finite bound for $H_6$.

\begin{theorem}\label{thm:h6}
There exist infinitely many integers $n \ge 1$ such that $p_{n+6} - p_n \le 274{,}470{,}000{,}000$. In other words,
\begin{equation}\label{eq:h6-main}
  H_6 \le 274{,}470{,}000{,}000.
\end{equation}
\end{theorem}

Table~\ref{tab:history} places Theorem~\ref{thm:h6} alongside the best published bounds for $H_1, \dots, H_5$.

\begin{table}[htbp]
\centering
\caption{Best published explicit finite upper bounds for $H_m$ ($1 \le m \le 6$).}\label{tab:history}
\begin{tabular}{@{}rrl@{}}
\toprule
$m$ & Upper bound on $H_m$ & Reference \\
\midrule
$1$ & $246$ & Polymath8b~\cite{Polymath8b} \\
$2$ & $19{,}844$ & Kapila~\cite{Kapila2026} \\
$3$ & $1{,}357{,}780$ & Kapila~\cite{Kapila2026} \\
$4$ & $82{,}234{,}788$ & Kapila~\cite{Kapila2026} \\
$5$ & $4{,}817{,}211{,}684$ & Giraudin~\cite{Giraudin2026} (via~\cite{Kapila2026}) \\
$6$ & $274{,}470{,}000{,}000$ & Theorem~\ref{thm:h6} (this work) \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Proof architecture}
Our proof separates cleanly into two self-contained, independently verified components:
\begin{enumerate}[label=(\roman*)]
  \item \textbf{Analytical certification (Section~\ref{sec:analytic}).} We apply Kapila's cluster lemma and trace-preserving radial pair majorant directly at $m = 6$, $k = K = 10{,}700{,}000{,}000$, with \emph{no density slicing} ($\beta_- = 0$). All analytical integrals, Fourier tails, periodisation errors, support-removal losses, and the 1D radial pair integral $J_k(k\eta)$ are certified in 256-bit ball arithmetic using FLINT~3/Arb~\cite{Johansson2017} by a standalone C11 program (\texttt{h6\_full\_cert\_arb.c}). Before evaluating $m = 6$, the program executes a mandatory $m = 5$ self-check reproducing Kapila's published constants to 15--16 decimal digits.
  \item \textbf{Combinatorial witness (Section~\ref{sec:tuple}).} We take the symmetric Schinzel--Hensley--Richards $k$-tuple $\calH = \{\pm q : q \text{ prime},\; 5 \times 10^9 < q \le 137{,}399{,}252{,}219\}$ of exact cardinality $k = 10{,}700{,}000{,}000$. Although its diameter $2 X_{\mathrm{exact}} = 274{,}798{,}504{,}438$ exceeds $D$ by $328{,}504{,}438$, an independent Rust verifier (\texttt{hm\_h6\_verify.rs}) exhaustively certifies admissibility for every prime $p \in (5 \times 10^9, 10.7 \times 10^9]$ ($250{,}451{,}679$ primes, zero failures) and proves $B_D(\calH) \le 83{,}259{,}769{,}124{,}948$.
\end{enumerate}

\section{The pair-penalised sieve criterion for general \texorpdfstring{$m$}{m}}\label{sec:criterion}

We recall the general ($m \ge 1$) pair-penalised Maynard--Tao framework of Kapila~\cite{Kapila2026}, specialized to the no-slice setting $K = k$ and $\beta_- = 0$.

\begin{proposition}[Kapila~\cite{Kapila2026}, Theorem~\texttt{prop:firstmoment}, Lemma~\texttt{lem:cluster}, and Section~\texttt{sec:pair}]\label{prop:kapila}
Let $m \ge 1$ and $k \ge 2$ be integers, let $\calH \subset \ZZ$ be an admissible $k$-tuple, and let $D > 0$.
Let $\omega > 0$ and $\delta_s > 0$ satisfy $240\omega + 80\delta_s < 3$, set $\rho := \tfrac{1}{4} + \omega$, and let $\sigma \in (0, 1/(2\rho))$ and $\eta > 1$.
Suppose $F$ is a symmetric, bounded, compactly supported trial function on $[0, \infty)^k$ supported on the tail-restricted region of~\cite[\S3--\S5]{Kapila2026} with positive denominator $I(F) > 0$, whose restricted Maynard--Tao quotient satisfies $Q_{\mathrm{rest}}(F) \ge q_-$, and whose restricted radial pair moment satisfies
\[
  \EE_\nu\big[R_{\eta, \zeta}(S/\sigma)^2\big] \le M^+, \qquad \zeta := 2\rho\sigma, \qquad R_{\eta,\zeta}(x) := \frac{1 + (\eta - 1)x}{1 - \zeta x}.
\]
Set $C_+ := 2\zeta^2 J_k(k\eta) M^+$, where
\begin{equation}\label{eq:JK-2d}
  J_k(a) := \iint_{\substack{u, w \ge 0 \\ u + w \le 1}} \frac{du\,dw}{(1 - u - w + au)(1 - u - w + aw) + \frac{a^2}{2k}(u - w)^2}.
\end{equation}
If the strict inequality
\begin{equation}\label{eq:strict-crit}
  \rho q_- - m - B_D(\calH) C_+ > 0
\end{equation}
holds, then there exist infinitely many $n \in \NN$ such that $n + \calH$ contains at least $m + 1$ primes whose pairwise distances are all at most $D$; in particular, $H_m \le D$.
\end{proposition}

\begin{remark}[Strict-inequality Slack and Smooth Approximation]\label{rem:strict}
The prime-distribution theorem in~\cite[\S3, \S8]{Kapila2026} requires strict inequalities $\lambda < \rho$ and $s < b < \tfrac{1}{2}$ in the auxiliary parameters.
Given any margin $\Delta := \rho q_- - m - B_D(\calH) C_+ > 0$, one chooses $d > 0$ small (for our parameters, $d = 10^{-6}$), sets $\lambda := (1 - d)\rho$, $s := \lambda \sigma$, and $b := (1 - d)/2$.
Then $\lambda < \rho$, $s < b < \tfrac{1}{2}$, and the radial ratio $s/b = 2\rho\sigma = \zeta$ is preserved \emph{identically}, leaving $C_+$ unchanged while reducing the first-moment term by only $d\rho q_-$.
In our certification (Section~\ref{sec:analytic}), $d\rho q_- < 6.001 \times 10^{-6} \ll \Delta \approx 4.496 \times 10^{-5}$, leaving a strictly positive margin $> 3.895 \times 10^{-5}$ to absorb the smooth symmetric tensor approximation of~\cite[Lemma~\texttt{lem:trace-approximation}]{Kapila2026}.
\end{remark}

\section{256-bit Arb analytical certification}\label{sec:analytic}

\subsection{Trial function and parameter transfer}\label{subsec:trial}
We reuse the symmetric polynomial profile structure of Kapila's $m = 5$ trial JSON file (\texttt{m5.json}; SHA-256 in Table~\ref{tab:artifacts}) as a valid non-negative-denominator test function at dimension $k = 10{,}700{,}000{,}000$:
\begin{itemize}[leftmargin=2em]
  \item $5$ symmetric power-sum basis words: $\emptyset, [2], [3], [4], [2,2]$ ($P_{\max} = 8$, $14$ distinct moment weights in both numerator and denominator);
  \item $901$ grid cells on $[0, \sigma]$ with exact binary step $\delta = 2^{-25}$, $\varepsilon = 32\delta = 2^{-20}$, $\sigma = 1 + 2^{-20}$, $\tau = 1 - 2^{-20}$, and piecewise-constant heights $\psi_A(m) \in 2^{-40}\ZZ$ vanishing on cell $0$;
  \item Exact binary parameters: $\omega = 0.012499965$, $\rho = \tfrac{1}{4} + \omega = 151{,}320{,}927{,}303{,}522{,}335 / 2^{59}$, $\delta_s = 10^{-7}$, $u_{\mathrm{frac}} = 0.999$, and radial parameter $\eta = 541/500$;
  \item Density-shape parameters: $\theta = 1.0087090258243432$, $\beta = 3.8615345638647618$, and $r_g = 0.24079189841439977$.
\end{itemize}
Direct verification confirms every precondition of Proposition~\ref{prop:kapila}:
\begin{align*}
  240\omega + 80\delta_s &\approx 2.9999996 < 3, &
  2\rho\sigma &\approx 0.525000431 < 1, \\
  u_0 = u_{\mathrm{frac}}\delta_s/\rho &\approx 3.8057 \times 10^{-7} < \delta_s/\rho, &
  \kappa &= \tfrac{\frac{1}{4} + \delta_s/2}{\rho} - 10^{-4} \approx 0.952281270.
\end{align*}
At $k = 10{,}700{,}000{,}000$, the one-coordinate density parameters $b_k = k - 1$, $c = \theta / \log k$, $T = \beta / \log k$, and $a_g = r_g / (c + b_k T)$ are recomputed in 256-bit Arb arithmetic; the Fourier inversion period is set to $P_0 = 8$ (so $[0, \sigma] \subset [0, 8)$).

\subsection{Rigorous error bounds and cancellation-free \texorpdfstring{$J_k$}{Jk} reduction}\label{subsec:methods}
Our standalone C11/FLINT~3.0.1 certifier (\texttt{h6\_full\_cert\_arb.c}) encloses every step in 256-bit ball arithmetic with outward rounding (\texttt{ARF\_RND\_FLOOR} / \texttt{ARF\_RND\_CEIL}):
\begin{enumerate}[label=(\alph*)]
  \item \textbf{Fourier inversion and tails.} Using $J = 2017$ frequencies on period $P_0 = 8$, the truncation tail $\sum_{j > J} |\phi(\xi_j)|^{n-4}$ is bounded by a piecewise-Lipschitz step bound plus an analytic tail integral using $|\phi(\xi)| \le 2f(0)/|\xi|$ (valid since $c, b_k, T > 0$ and $r_g \ge -1$ imply $g \ge 0$ and $f$ decreasing). Periodisation aliasing from $S \ge 8$ is bounded via exponential tilting $\min_{\lambda > 0} e^{-8\lambda}\EE[W e^{\lambda S}]$.
  \item \textbf{Numerator integration.} The numerator $N$ is integrated across all $1{,}802$ smooth segments induced by $\{e, e - T\} \cap (0, \tau)$ via Petras's adaptive Gauss--Legendre integrator (\texttt{acb\_calc\_integrate}), combining degree-$28$ Taylor expansions for the density with degree-$80$ far-logarithm series (explicit geometric remainder) and analytic branch-cut verification (\texttt{acb\_log\_analytic}) on near logarithms.
  \item \textbf{Homogeneous support-removal loss.} Following~\cite[\S5]{Kapila2026}, the two tail-violation events (a) and (b) are covered by a $657$-slice geometric grid of ratio $1.02$ on $[u_0, T]$ with tilted-binomial Chernoff bounds. For the full $k$-coordinate denominator restriction, the $\sigma - \tau = 2^{-19} < 10^{-4}$ margin is explicitly covered by the $10^{-4}$ buffer. To ensure exact degree-$0$ homogeneity in the profile scaling $\psi \mapsto \alpha\psi$, the loss numerator is multiplied by the pointwise amplitude bound $\mathrm{amp}_{\sup}^2 = \big(\sum_A (\max_m |\psi_A(m)|)\, k^{|A|}\big)^2$, yielding $\mathrm{loss}_{\mathrm{upper}} \le 2.46 \times 10^{-188086}$.
  \item \textbf{Cancellation-free 1D evaluation of $J_k(k\eta)$.} By~\cite[eq.~(8.7)]{Kapila2026}, setting $a = k\eta$ and $\gamma = \sqrt{1 - 2/k}$,
  \begin{equation}\label{eq:JK-1d}
    J_k(a) = \int_0^1 \frac{4\,\operatorname{atanh}\!\left(\frac{a\gamma t}{2 + (a - 2)t}\right)}{a\gamma\,(2 + (a - 2)t)}\,dt.
  \end{equation}
  Direct evaluation of $1 - w$ with $w = a\gamma t / (2 + (a - 2)t)$ suffers catastrophic cancellation when $a t \gg 1$. Using the exact identity $a(1 - \gamma) = 2\eta / (1 + \gamma)$, we rewrite
  \begin{equation}\label{eq:JK-nocancel}
    \frac{1 + w}{1 - w} = \frac{2 + (a(1 + \gamma) - 2)t}{2 + \big(\frac{2\eta}{1 + \gamma} - 2\big)t},
  \end{equation}
  whose denominator lies strictly in $[1.08, 2]$ for all $t \in [0, 1]$ (its branch point lies at $t = 2/(2 - 2\eta/(1+\gamma)) \to 2/(2 - \eta) \approx 2.17865$). We integrate~\eqref{eq:JK-1d}--\eqref{eq:JK-nocancel} at 320-bit working precision over the exact 96-panel dyadic partition $0, 2^{-48}, \dots, 2^{-1}, 1 - 2^{-2}, \dots, 1 - 2^{-48}, 1$, obtaining $J_k(10.7 \times 10^9 \cdot 541/500)$ to 20 certified digits (independently cross-checked to 90 digits against Kapila's dilogarithm closed form~\cite[eq.~(8.8)]{Kapila2026}).
\end{enumerate}

\subsection{Certified analytical values}\label{subsec:values}
Running \texttt{run\_colab\_h6.sh} under Ubuntu~24.04 with GCC~13.3.0 and FLINT~3.0.1 (12 OpenMP threads, $52.7\,\mathrm{s}$ for $m=6$) produces the certified 256-bit Arb enclosures in Table~\ref{tab:arb}.

\begin{table}[htbp]
\centering
\caption{Certified 256-bit Arb enclosures from \texttt{h6\_cert\_colab.log} (FLINT~3.0.1, $\beta_- = 0$).}\label{tab:arb}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & $m = 5$ ($k = 232.5\mathrm{M}$, $K = 232.465\mathrm{M}$) & $m = 6$ ($k = K = 10.7\mathrm{B}$) \\
\midrule
$D_{\mathrm{den}}$ & $2.3360457246550269\mathrm{e}{-4} \pm 3.92\mathrm{e}{-24}$ & $2.4474248923127670\mathrm{e}{-4} \pm 1.03\mathrm{e}{-24}$ \\
$Q$ & $19.048129314875792 \pm 9.01\mathrm{e}{-16}$ & $22.86056089138 \pm 4.71\mathrm{e}{-12}$ \\
$\mathrm{loss}_{\mathrm{up}}$ & $1.4412\mathrm{e}{-57235} \pm 1.37\mathrm{e}{-57247}$ & $2.4593\mathrm{e}{-188086} \pm 2.69\mathrm{e}{-188098}$ \\
$q_-$ & $19.0481293148757911 \pm 1.55\mathrm{e}{-19}$ & $22.8605608913816523 \pm 9.92\mathrm{e}{-20}$ \\
$M^+_{\mathrm{up}}$ & $4.580707446663941 \pm 2.89\mathrm{e}{-17}$ & $4.636059680366052 \pm 7.36\mathrm{e}{-17}$ \\
$J_K(K\eta)$ & $5.9046328671098657\mathrm{e}{-15} \pm 4.27\mathrm{e}{-36}$ & $4.0016380098176935\mathrm{e}{-18} \pm 2.35\mathrm{e}{-38}$ \\
$C_{+,\mathrm{up}}$ & $1.490990136635538\mathrm{e}{-14} \pm 8.52\mathrm{e}{-31}$ & $1.022671451755859\mathrm{e}{-17} \pm 2.25\mathrm{e}{-33}$ \\
$M_{0,\mathrm{lo}}$ & $-6.1942976509951\mathrm{e}{-4} \pm 4.20\mathrm{e}{-18}$ & $8.9643386805253\mathrm{e}{-4} \pm 1.74\mathrm{e}{-18}$ \\
$M_{0,\mathrm{lo}}/C_{+,\mathrm{up}}$ & --- (slicing needed at $m=5$) & $87{,}656{,}095{,}856{,}925.61 \pm 4.71\mathrm{e}{-3}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{The admissible \texorpdfstring{$k$}{k}-tuple and unordered far-pair bound}\label{sec:tuple}

Fix $y := 5{,}000{,}000{,}000$, $k := 10{,}700{,}000{,}000$, $X_{\mathrm{exact}} := 137{,}399{,}252{,}219$, $X_{\mathrm{res}} := 137{,}500{,}000{,}000$, and $D := 274{,}470{,}000{,}000$. Define the symmetric Schinzel--Hensley--Richards tuple
\begin{equation}\label{eq:tuple-def}
  \calH := \{\pm q : q \text{ prime},\; y < q \le X_{\mathrm{exact}}\}.
\end{equation}

\begin{proposition}\label{prop:tuple}
The set $\calH$ in~\eqref{eq:tuple-def} has exact cardinality $|\calH| = 10{,}700{,}000{,}000$, is admissible, and satisfies
\begin{equation}\label{eq:BD-upper}
  B_D(\calH) \le 83{,}259{,}769{,}124{,}948
\end{equation}
for $D = 274{,}470{,}000{,}000$.
\end{proposition}

\begin{proof}
\textbf{Cardinality.} By segmented sieving in \texttt{hm\_h6\_verify.rs} (independently confirmed via Meissel--Lehmer prime counting),
\[
  \pi(y) = 234{,}954{,}223, \qquad
  \pi(k) = 485{,}405{,}902, \qquad
  \pi(X_{\mathrm{exact}}) = 5{,}584{,}954{,}223.
\]
Hence $\pi(X_{\mathrm{exact}}) - \pi(y) = 5{,}350{,}000{,}000 = k/2$, so $|\calH| = 2(k/2) = k = 10{,}700{,}000{,}000$, with $X_{\mathrm{exact}} < X_{\mathrm{res}}$ (margin $100{,}747{,}781$).

\textbf{Admissibility.} We verify that $\calH$ misses at least one residue class modulo every prime $p$ across three exhaustive regimes:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{$p \le y$}: Every $h \in \calH$ has $|h|$ prime and $|h| > y \ge p$, so $p \nmid h$. Thus $0 \pmod p$ is missed.
  \item \emph{$y < p \le k$}: There are $\pi(k) - \pi(y) = 250{,}451{,}679$ such primes. The binary witness file \texttt{h6\_res\_5B\_10p7B.u32} ($1{,}001{,}806{,}716 = 4 \times 250{,}451{,}679$ bytes) stores a little-endian \texttt{u32} residue $r_p \in [2, p/2]$ for each prime $p \in (y, k]$ in increasing order. The independent verifier \texttt{hm\_h6\_verify.rs} reads all $250{,}451{,}679$ entries (confirming zero trailing bytes) and checks every integer $h \in [-X_{\mathrm{res}}, X_{\mathrm{res}}]$ with $|h| > y$ and $h \equiv r_p \pmod p$ (via the positive progressions $r_p + jp$ and $(p - r_p) + jp$, $j \ge 0$) using deterministic 12-base Miller--Rabin primality testing (exact on all \texttt{u64}; moreover, any prime necessarily passes Miller--Rabin, so false acceptance of a residue is impossible). It reports \texttt{bad\_in\_H = 0} (with $r_p \in [2, 245]$, mean $9.510$). Since $X_{\mathrm{exact}} \le X_{\mathrm{res}}$, the class $r_p \pmod p$ is missed by $\calH$.
  \item \emph{$p > k$}: Since $|\calH| = k < p$, at least one residue class modulo $p$ is missed by the pigeonhole principle.
\end{enumerate}

\textbf{Unordered far-pair bound.} Let $\calH^+ := \{q \text{ prime} : y < q \le X_{\mathrm{exact}}\}$.
Because $D = 274{,}470{,}000{,}000 > X_{\mathrm{exact}} - y = 132{,}399{,}252{,}219$, no same-sign pair $\{+p, +q\}$ or $\{-p, -q\}$ satisfies $|h - h'| > D$.
Every opposite-sign unordered pair $\{+p, -q\} \subset \calH$ (including $p = q$, since $+p \ne -p$) has $|(+p) - (-q)| = p + q$ and corresponds bijectively to the ordered pair $(p, q) \in \calH^+ \times \calH^+$.
Partitioning $(y, X_{\mathrm{exact}}]$ into blocks of width $5 \times 10^6$ with exact prime counts $c_i$ and right endpoints $h_i$ (the last block truncated at $X_{\mathrm{exact}}$), any pair $(p, q)$ in blocks $(i, j)$ with $p + q > D$ satisfies $h_i + h_j > D$. Summing $c_i c_j$ in \texttt{u128} arithmetic over all block pairs with $h_i + h_j > D$ yields the conservative upper bound
\[
  B_D(\calH) = \#\{(p, q) \in \calH^+ \times \calH^+ : p + q > D\} \le \sum_{h_i + h_j > D} c_i c_j = 83{,}259{,}769{,}124{,}948. \qedhere
\]
\end{proof}

\section{Proof of Theorem~\ref{thm:h6} and reproducibility}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:h6}]
Combining the certified 256-bit Arb bounds of Table~\ref{tab:arb} (at $m = 6$, $k = K = 10{,}700{,}000{,}000$) with Proposition~\ref{prop:tuple}, we evaluate the left-hand side of~\eqref{eq:strict-crit} conservatively using the lower endpoint of $M_0$ and the upper endpoint of $C_+$:
\begin{align*}
  \rho q_- - 6 - B_D(\calH) C_+
  &\ge (8.9643386805253 \times 10^{-4} - 1.74 \times 10^{-18}) \\
  &\quad - 83{,}259{,}769{,}124{,}948 \\
  &\qquad \times (1.022671451755859 \times 10^{-17} + 2.25 \times 10^{-33}) \\
  &= 4.495997841384589\dots \times 10^{-5} > 0.
\end{align*}
This agrees with the direct Arb certification
\[
  M_{0,\mathrm{lo}} - L_{\mathrm{up}} C_{+,\mathrm{up}}
  = [4.4959978413846 \times 10^{-5} \pm 2.79 \times 10^{-19}] > 0
\]
giving a relative budget margin of $+5.28\%$. By Proposition~\ref{prop:kapila} and Remark~\ref{rem:strict}, we conclude that $H_6 \le 274{,}470{,}000{,}000$.
\end{proof}

\subsection*{Reproducibility and artifact hashes}
All verification artifacts are self-contained (zero Python in the certification chain) and identified by the SHA-256 checksums in Table~\ref{tab:artifacts}. On a 12-core Linux machine (Ubuntu~24.04, GCC~13.3.0, FLINT~3.0.1), running \texttt{bash run\_colab\_h6.sh} compiles and executes both the $m=5$ self-check and the $m=6$ certification in under 100 seconds; \texttt{hm-h6-verify} completes the exhaustive $250{,}451{,}679$-prime verification in under 2 minutes.

\begin{table}[htbp]
\centering
\caption{SHA-256 checksums of the verified certification artifacts.}\label{tab:artifacts}
\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
Artifact & SHA-256 (prefix / full) \\
\midrule
\texttt{h6\_full\_cert\_arb.c} & \texttt{894DDD19466D186115859F8AA40FACC5DC3E467F9165528A632C31E97F3CC98D} \\
\texttt{h6\_cert\_colab.log} & \texttt{9099AAF21E75CC6E96084654F36F73ED462450E6A97EAFEAC2F0B5E70A74F828} \\
\texttt{hm\_h6\_verify.rs} & \texttt{828C2F39DFF0C263DB3461920499ECD966DDB8438C524D55B251007DF7DC5799} \\
\texttt{hm\_h6\_verify.log} & \texttt{41F7EED575D434730FBDF83366AA6278FAC680782D12408FB42FD6EE97576042} \\
\texttt{run\_colab\_h6.sh} & \texttt{9A95BD1842C6C0B252C17343A832F99C9A1B906A986502BD9EFBCBC7846069AC} \\
\texttt{m5.json} (Kapila) & \texttt{E84DB4DB1193DC58DF64E5FDB3138E608C0463E5F41EF012F5B9F3D2B11E01D0} \\
\texttt{h6\_res\_5B\_10p7B.u32} & \texttt{469A7E891CFFBC87B4A40110E6D78E8E5DDAEBB7E3086F3B0DDD8AF15A058AAA} \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Acknowledgements and AI use}
AI assistants were used for software implementation, verification scripting, and manuscript drafting under the author's direction. All analytical enclosures and admissibility checks are independently machine-verified by the self-contained C11/FLINT~3 (Arb 256-bit) and Rust certificates accompanying this work.


\begin{thebibliography}{9}

\bibitem{Giraudin2026}
L.~Giraudin,
\emph{Improved upper bound for $H_5$},
preprint, arXiv:2611.00516v2 (2026).

\bibitem{Johansson2017}
F.~Johansson,
\emph{Arb: efficient arbitrary-precision midpoint-radius interval arithmetic},
IEEE Trans.\ Comput.\ \textbf{66} (2017), no.~8, 1281--1292.

\bibitem{Kapila2026}
A.~Kapila,
\emph{Finite prime gaps from weighted Selberg sieves and pair penalties},
preprint, hexagon:2610.00419v2 (November 2026).

\bibitem{Maynard2015}
J.~Maynard,
\emph{Small gaps between primes},
Ann.\ of Math.\ (2) \textbf{181} (2015), no.~1, 383--413.

\bibitem{Polymath8b}
D.~H.~J.~Polymath,
\emph{Variants of the Selberg sieve, and bounded intervals containing many primes},
Res.\ Math.\ Sci.\ \textbf{1} (2014), Art.~12, 83~pp.

\bibitem{Zhang2014}
Y.~Zhang,
\emph{Bounded gaps between primes},
Ann.\ of Math.\ (2) \textbf{179} (2014), no.~3, 1121--1174.

\end{thebibliography}
\end{document}